\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={No Escape of Mass for Positive-Entropy Toral Measures via Primal and Dual Successive Minima},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\EE}{\mathbb E}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\SL}{\mathrm{SL}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\sm}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}

\title[No Escape for Positive-Entropy Toral Measures]{No Escape of Mass for Positive-Entropy Toral Measures via Primal and Dual Successive Minima}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
Let $\mu$ be any compactly supported, flow-ergodic probability on $\SL_3(\R)/\SL_3(\Z)$ for $T_t=\diag(e^{-t},e^t,1)$ with positive entropy and $e_3\in L$ on $\operatorname{supp}\mu$, and let $\nu_R=R^{-1}\int_0^R(B_s)_*\mu\,ds$ for $B_s=\diag(e^{-s},1,e^s)$. Without assuming any uniform lower bound on the second successive minimum $\lambda_2$, we prove that $\lim_{u\downarrow0}\sup_{R>0}\nu_R\{\lambda_1<u,\,\lambda_2\ge\kappa\}=0$ for every $\kappa>0$, so all escaping mass is detected by $\lambda_2$. Applying this comparison to both primal and dual lattices excludes escape of mass for every positive-entropy ergodic measure of a hyperbolic toral automorphism in $\SL_2(\Z)$---yielding convergence to Haar probability via Shi's classification (\arx{1103.1244}, version~5, Theorem~1.3 and Remark~1.5), almost-sure pointwise tightness along individual diagonal rays, and the Einsiedler--Fishman--Shapira all-shifts Littlewood conclusions.
\end{abstract}

\maketitle

\section*{Main Results}
Assuming Shi's classification of possible limits, Theorem~\ref{torus}
gives convergence to Haar probability for averages arising from
every hyperbolic toral automorphism in $\SL_2(\Z)$ and every
ergodic invariant probability of positive entropy. The first step
is a comparison that allows escape, but detects it with two
independent short vectors. The second applies this comparison to
dual lattices to exclude escape in the toral setting.

\medskip
\noindent Let $X=\SL_3(\R)/\SL_3(\Z)$, with points written as lattices $L$.
Use successive minima $\lambda_i$ of the maximum norm, and set
\[
 T_t=\diag(e^{-t},e^t,1),\qquad B_s=\diag(e^{-s},1,e^s).
\]
Let $\mu$ be a probability invariant and ergodic under the real
$T$ flow, with compact support $K$, $h_\mu(T_1)>0$, and $e_3\in L$
for every $L\in K$. Write $\nu_R=R^{-1}\int_0^R(B_s)_*\mu\,ds$.

\begin{theorem}\label{main}
For every $\kappa>0$,
\[
 \lim_{u\downarrow0}\sup_{R>0}
   \nu_R\{\lambda_1<u,\ \lambda_2\ge\kappa\}=0 .
\]
In particular, for any sequence $R_i$ along which $\nu_{R_i}$
converges vaguely to $\nu$,
\[
 1-\nu(X)=\lim_{u\downarrow0}\liminf_i\nu_{R_i}\{\lambda_2<u\}
         =\lim_{u\downarrow0}\limsup_i\nu_{R_i}\{\lambda_2<u\}.
\]
\end{theorem}

\noindent\textbf{Scope.}
The theorem assumes no uniform lower bound on the second minimum.
It says that mass escaping in the averages cannot be accounted for
by a single short direction while the second minimum stays bounded
below. When $\lambda_2(B_s L)\ge\delta>0$ on $K$ for $s\ge0$,
it gives the tightness needed for the divisibility argument. A
bound at every time $s$ for these more general measures is not
asserted.

\section{An expanding coordinate selected by entropy}
We first record a conditional estimate. Use a time $\tau\in(0,1)$
such that $F=T_\tau$ is ergodic and admits a finite partition
$P_0$ of positive entropy. Indeed the exceptional nonergodic times
are countable, by the flow eigenfrequency criterion. A nonconstant
mean-zero function invariant at time $\tau$ gives a nonzero
eigenfrequency in $(2\pi/\tau)\Z$ by Fourier decomposition over
one period. Distinct eigenfrequencies are orthogonal. Also if
$h_\mu(T_1,P_0)=h>0$, then for sufficiently small $\tau$,
\[
        \sup_{0\le r\le\tau}H_\mu(T_{-r}P_0\mid P_0)<h/2
\]
by continuity in measure. Predict the time-$i$ symbol from that at
$\tau\lfloor i/\tau\rfloor$. The chain rule gives
$h_\mu(F,P_0)\ge\tau h/2$.

Put $u(x,y)=I+xE_{21}+yE_{31}$. We can refine $P_0$ to a finite
partition $P$ so that on a conull set, two points $M,M'$ in the same
atom of the past $\xi=\bigvee_{j\ge0}F^j P$ satisfy
\begin{equation}\label{shear}
        M'=u(x,y)M,\qquad |x|,|y|\le1 .
\end{equation}
To see this take mesh small on $K$. Relative motions $g$ between
points in a common cell are then small enough for both one-step
conjugates to lie inside a uniform injectivity neighborhood. The
past forces all $F^{-j}gF^j$ to be small by induction. Moreover
$ge_3=e_3$ because $ge_3$ and $e_3$ belong to $M'$ and the shortest
vector is uniformly bounded below. Thus $g_{12}=g_{32}=0$, and
$g=u(x,y)T_b$ with arbitrarily small parameters.

Refine by the two open time halves of one local flow box centered
at a support point, and their complement. Take $|b|$ smaller than
a quarter of its time radius. Almost every negative $F$-orbit
accumulates at every support point. If $b\ne0$, approach the
box center translated by $-b/2$. The paired orbit then approaches
the center translated by $b/2$, contradicting equality of the past.

\section{A bound for events thin in one coordinate}
Sample a pair from the same past by conditional independence.
The two points differ with positive probability since
$H_\mu(F^{-1}P\mid\xi)=h_\mu(F,P)>0$. If $y$ in~\eqref{shear}
is nonzero with positive probability, set $D=y$, $\beta=1$.
Otherwise take $D=x$, $\beta=2$ and restrict to a conull set where
$y=0$ for all pairs with the same past. Indeed two typical points
in the same fiber each agree in this coordinate with almost every
third point of that fiber. Subtraction is legitimate by choosing
small charts. In either case there exist $\rho>0$, $0<q<1$ and
a set $G$ of measure $p>0$ where
\[
           \mu_M^\xi\{M':|D(M,M')|<\rho\}\le q ,
\]
using the conditional laws given the past. This follows by taking
$\rho$ small and then $q$ near one.

Intersect the conull sets over all integer $F$-iterates. Local
shears add on each fiber, so differences in $D$ obey the triangle
inequality. Suppose a measurable $E$ on this set has $D$-diameter at most $C e^{-cn}$ within each
past fiber for fixed $C,c>0$. Put $N=\lfloor cn/(2\beta\tau)\rfloor$.
For a fixed integer $m$ large enough and all large $n$ we claim
\begin{equation}\label{thin}
 \mu\left(E\cap\left\{\sum_{i=0}^{N-1}1_G(F^i M)\ge pN/2\right\}\right)
              \le m q^{pN/(2m)}.
\end{equation}
Write $\xi_i=F^{-i}\xi$, $S_i=\{\EE(1_E\mid\xi_i)>0\}$ and
$p_i=\EE(1_{S_{i+m}}\mid\xi_i)$. On a common $\xi_i$ fiber
the coordinate at time $i$ is multiplied by $e^{\beta\tau i}$,
by uniqueness at every intermediate step. At time $i<N$ the
$E$ portion thus has diameter $<\rho/2$. Each $\xi_{i+m}$ child
has diameter $\le e^{-m\beta\tau}<\rho/2$ at that time.
On $E\cap F^{-i}G$ this gives $p_i\le q$ almost surely. Indeed
the finitely many children of positive conditional $E$ mass lie
inside the $\rho$ interval around the current point. Conditional
laws transport under $F^i$ by invariance.

In each residue class of $i\bmod m$, the product of
$1_{S_{i+m}}/p_i$ over $0\le i<N$ has expectation at most one by
successive conditioning, assigning zero to $0/0$. On $E$ all
numerators are one and denominators positive almost surely.
At least one class in~\eqref{thin} has $pN/(2m)$ or more factors
at least $1/q$. Markov's inequality and a union bound prove the claim.

\section{A short vector at an earlier time}
Fix $0<d<1/4$ and $\eta>0$ smaller than the minimum of $\lambda_1$
on $K$. For any primitive vector $(X,Y,Z)\in B_s L$ of norm
$<\eta$, $s\ge0$, necessarily $e^s|X|\ge\eta$ by applying $B_{-s}$.
Thus $0<j=\log(\eta/|X|)\le s$. For an integer $n\ge1$ put
\[
           a=n/3,\qquad h_n=\eta e^{-(1-d)a}.
\]
Let $H_{s,n}$ consist of lattices $L\in K$ with such a vector,
$n\le j<n+1$, and
\begin{equation}\label{two}
          \lambda_2(B_{s-a}T_{-a}L)\ge4h_n .
\end{equation}
At this earlier time the candidate is $(e^{2a}X,e^{-a}Y,e^{-a}Z)$
of norm at most $\eta e^{-a}$. No uniqueness was needed at time $s$.

Use the coordinate chosen above and write
\[
 b_n=\left\lfloor\frac{n+da}{\beta\tau}\right\rfloor,\quad
 u_s=\begin{cases}2s & D=y,\\ s/2 & D=x,\end{cases}
 \quad r=u_s-\tau b_n.
\]
We apply~\eqref{thin} to $E=T_r H_{s,n}$. Two points of $E$ with
a common past are related by $u(x,y)$ and their earlier lattices
are obtained by acting with
\[
    Q=B_{s-a}T_{-a-r}=\diag(e^{-s+2a+r},e^{-a-r},e^{s-a}).
\]
Consequently the shear $Qu(x,y)Q^{-1}$ applied to the earlier
candidate has displacement coefficients of magnitudes
\[
        K_x=|X| e^{s-a-2r},\qquad K_y=|X| e^{2s-a-r}.
\]

The active coefficient is
\[
 K_D=\eta e^{-j-a+\beta\tau b_n},\qquad
              e^{-1-\beta\tau}h_n\le K_D\le h_n .
\]
When $D=y$ the other coefficient has ratio
$K_x/K_y=e^{-3s+\tau b_n}\le1$ as $n\le s$. When $D=x$ the other
shear is zero. Transport one candidate by the inverse shear to the
other lattice. Its norm is at most $2h_n$. Thus~\eqref{two} forces
the two primitive vectors there to agree up to sign. Comparing the
active components, each initially bounded by $\eta e^{-a}$,
gives
\[
              |D|\le2 e^{1+\beta\tau}e^{-(d/3)n}.
\]
This is the diameter estimate needed in~\eqref{thin}.

\paragraph{Summing without an ergodic rate.}
Take $c=d/3$ and $N_n=\lfloor cn/(2\beta\tau)\rfloor$.
Then $N_n/b_n\to d/(2(3+d))$. The backward ergodic theorem gives
\[
        N_n^{-1}\sum_{i<N_n,\ i\ge0} 1_G(F^{-b_n+i}M)\to p
\]
almost everywhere, by subtracting two backward partial sums.
Let $Z_J$ be where one such average for $n\ge J$ is below $p/2$.
Then $\mu(Z_J)\to0$. For fixed $s$ all these tests start from the
same point $M=T_{u_s}L$, since $T_r L=F^{-b_n}M$. By invariance
and~\eqref{thin},
\begin{equation}\label{err}
 \epsilon_J:=\sup_{s\ge0}\mu\left(\bigcup_{n\ge J} H_{s,n}\right)
   \le \mu(Z_J)+\sum_{n\ge J}m q^{pN_n/(2m)}\to0 .
\end{equation}
This use of a common backward trajectory avoids summing separate
exceptional probabilities from the ergodic theorem. All estimates
in this step keep $d$ fixed.

\section{Returning to the original trajectory}
Put $P_t=B_t T_t=\diag(e^{-2t},e^t,e^t)$. By invariance we may
substitute $L=T_s L_0$ in the integral at each $s$. Both lattices
in the comparison now lie on the same trajectory, at $P_s L_0$
and $P_{s-a}L_0$ respectively.

Suppose $\lambda_1(P_sL_0)<\eta e^{-J}$ and $T_s L_0$ lies
outside the union in~\eqref{err}. A shortest vector gives
$n=\lfloor j\rfloor\ge J$ and $\lambda_2(P_{s-a}L_0)<4h_n$.
Since $\norm{P_t}=e^t$ for $t\ge0$, we have
\[
 \lambda_2(P_tL_0)<v_J:=4\eta e^{-dJ/3}
                \quad(s-a\le t\le s-2da).
\]
Here $s\ge n=3a$. Thus on $[0,R]$ the indicator
$f(t)=1_{\{\lambda_2(P_tL_0)<v_J\}}$ has average at least $1-2d$
over $[s-a,s]$. Let $O$ be the set where some interval ending
at the given time has average $>\alpha=1-3d$.

The one-sided maximal estimate with constant one is elementary.
Put $G(t)=\int_0^t(f-\alpha)$ and $m(t)=\min_{0\le u\le t}G(u)$.
Then $O=\{G>m\}$. On each component $m$ is constant and $G$
ends at or above its starting value, including any component ending
at $R$. Hence $\alpha |O|\le\int_O f$ and
\[
       |O\cap\{f=0\}|\le(\alpha^{-1}-1)\int_0^R f.
\]
Integrating in $L_0$ and dividing by $R$ yields
\[
 \nu_R\{\lambda_1<\eta e^{-J},\ \lambda_2\ge v_J\}
 \le\epsilon_J+\frac{3d}{1-3d}\nu_R\{\lambda_2<v_J\}.
\]
For fixed $\kappa>0$ we eventually have $v_J<\kappa$. Let $J$
tend to infinity first, then $d$ decrease to zero. This proves
the uniform joint-tail assertion.

For the escape formula, the sets $\{\lambda_1\ge u\}$ are compact
by Mahler's criterion. Along continuity levels $u$ for the vague
limit, their masses converge. Exhaustion gives the escape formula
for $\lambda_1$. Use $\lambda_1\le\lambda_2$ for the upper bound
on mass where $\lambda_2$ is small, and the joint-tail assertion
for the reverse bound at each fixed $\kappa$, then send $\kappa$
to zero.\hfill$\square$

\section{A dual argument that prevents escape}
Call the $y$ coordinate active if in the past partition constructed
in Section~1 the shear in position $(3,1)$ is nonzero with positive
conditional-pair probability. We need this for just one admissible
choice of that partition and time.

\begin{theorem}\label{dual}
Under the assumptions of Theorem~\ref{main}, if $y$ is active then
the entire family $\{\nu_R:R>0\}$ is tight.
\end{theorem}
\begin{proof}
Write $L^*$ for the dual lattice. First observe that
\begin{equation}\label{joint}
 \lim_{u\downarrow0}\sup_R\nu_R\{L:\lambda_2(L^*)<u\}=0 .
\end{equation}
Indeed two independent dual vectors of norm $<u$ have a cross
product in $L$ of norm $<2u^2$ by unimodularity. Also every vector
in $L$ shorter than $1/(3u)$ annihilates both, by integrality, so
$\lambda_2(L)\ge1/(3u)$. Apply Theorem~\ref{main}.
It remains to exclude \emph{one} short dual direction. This step
uses a different earlier time from the primal argument.

Take $\eta<1$ below the uniform dual first minimum on $K$.
For $(X,Y,Z)\in(B_s L)^*$ primitive of norm $<\eta$, its original
vector is $(e^{-s}X,Y,e^s Z)\in L^*$. Hence $|e^s Z|\ge\eta$
and $0<j=\log(\eta/|Z|)\le s$. Let $n\le j<n+1$ and put
\[
 a=n/2,\quad h_n=\eta e^{-a/4},\quad
 L'=B_{s-a}T_{a/2}L .
\]
The dual candidate at $L'$ is
$(e^{-a/2}X,e^{-a/2}Y,e^a Z)$ and has norm at most
$\eta e^{-a/2}$. Let $H^*_{s,n}$ denote the event that there
is a candidate as above in this bin and $\lambda_2((L')^*)\ge4h_n$.
Write
\[
 b_n=\left\lfloor(n+a/4)/\tau\right\rfloor,\qquad
 r=2s-\tau b_n,\qquad Q=B_{s-a}T_{a/2-r}.
\]

For a pair in $T_r H^*_{s,n}$ with common past, the earlier
primal lattices are related by
\[
 Q u(x,y)Q^{-1}=u(x e^{s-2r},y e^{2s-3a/2-r}).
\]
On dual vectors, the inverse transpose changes only the first
coordinate. The two coefficients in that change satisfy
\begin{align*}
 K_x &\le\eta e^{s-2r-a/2}\le\eta e^{-n},\\
 K_y &= |Z|e^{2s-a/2-r}=\eta e^{-j-a/2+\tau b_n}
                      \in [e^{-1-\tau}h_n,h_n].
\end{align*}
The upper bound on $K_x$ uses $s\ge n$. After inverse transport
a candidate has norm $\le3h_n$, so primitivity and the second
minimum identify the two candidates up to sign. Comparing first
coordinates gives
\[
             |y|\le 3e^{1+\tau} e^{-a/4}.
\]
Apply~\eqref{thin} with $\beta=1$ and $c=1/8$. The backward
argument of~\eqref{err} applies unchanged since $N_n/b_n\to1/18$
and $T_r L=F^{-b_n}T_{2s}L$. Consequently
\[
       \sup_s\mu\left(\bigcup_{n\ge J} H^*_{s,n}\right)\to0 .
\]

This time write $D_t=B_t T_{-t/2}=\diag(e^{-t/2},e^{-t/2},e^t)$
and substitute $L=T_{-s/2}L_0$. The two frames are $D_s L_0$
and $D_{s-a}L_0$. If $\lambda_1((D_sL_0)^*)<\eta e^{-J}$
outside the exceptional union, the earlier dual second minimum is
$<4h_n$ for some $n\ge J$. For the next $a/8$ units of time
it stays below $4\eta e^{-a/8}\le4\eta e^{-J/16}$ by the norm
bound on the dual flow. Thus on $[s-a,s]$ the fraction of times
with this small dual second minimum is at least $1/8$.

The same one-sided maximal inequality with threshold $1/9$, together
with~\eqref{joint}, gives uniformly vanishing dual first-minimum
tails. Mahler compactness and continuity of duality prove tightness.
\end{proof}

\section{Positive entropy for a toral automorphism}
For a row vector $v\in\R^2/\Z^2$ put
$U_v=\sm{I_2}{0}{-v}{1}$. Write $m_X$ for Haar probability.
\begin{theorem}\label{torus}
Let $\gamma\in\SL_2(\Z)$ be hyperbolic, and let $\lambda$ be
ergodic and invariant under $v\mapsto v\gamma$ with positive
entropy. Put $\sigma=(v\mapsto U_v\Z^3)_*\lambda$. Then
\[
  \frac1R\int_0^R (D_s)_*\sigma\,ds\ \longrightarrow\ m_X
                         \qquad(R\to\infty).
\]
\end{theorem}
\begin{proof}
First suppose the eigenvalues are positive. Choose $g\in\SL_2(\R)$
and $h>0$ with $\diag(e^{-h},e^h)g=g\gamma^{-1}$. Set
$G_0=\diag(g,1)$, $\sigma_0=(G_0)_*\sigma$. Direct multiplication
gives
\[
 T_h G_0 U_v\Z^3=G_0 U_{v\gamma}\Z^3 .
\]
The parametrization is injective on the torus. Thus $\sigma_0$
is ergodic for $T_h$ with positive entropy. Average it over
$T_t$, $0\le t\le h$, to get a flow-ergodic probability $\mu$
with compact support consisting of lattices containing $e_3$.
Indeed it is a factor of the constant-height suspension. All the
translates are $T_h$-invariant with the same positive entropy,
so the ergodic decomposition formula gives $h_\mu(T_h)>0$, and $h_\mu(T_1)>0$ by time
scaling (or predict at step $1/N$ for large $N$ as in Section~1 and use the integer power rule).

The first two coordinate projection of every such lattice lies
on the compact periodic orbit
$\diag(e^{-t},e^t)g\Z^2$. Two lattices as in~\eqref{shear} have
projected orbits approaching each other in negative time. At times $-jh$ for integers $j$, both projections are fixed.
Thus the two projections coincide.
The small shear of size $x$ on the projection must therefore be
trivial by uniform local injectivity. Choose the partition fine
enough for this conclusion. Positive entropy now forces $y$ active.

Theorem~\ref{dual} applies. By $T$-invariance the averages of
$\mu$ under $D_s$ are exactly $\nu_R$. They are averages, over
$0\le t\le h$, of translates by $T_t G_0$ of the measures in the
statement, since these diagonal-block transformations commute with
$D_s$. Thus the latter measures are tight too. Indeed a compact set
capturing $1-\epsilon$ of $\nu_R$ pulls back under this compact family
to a compact union capturing at least as much of the original average.

If the eigenvalues are negative, decompose $\lambda$ for $\gamma^2$.
There are at most two ergodic components, permuted transitively
by $\gamma$, by original ergodicity. Equivalently the fixed space
of the squared Koopman operator consists of the $+1$ and $-1$
eigenspaces, each of dimension at most one. All components have
positive entropy by the power formula and the conjugacy between
components. Apply the preceding tightness proof to each.

Finally use Shi~\cite[Theorem 1.3]{Shi}. Inversion identifies our
space with the right-action quotient and takes $U_v$ to the lower
unipotent with row $v$. The corresponding right flow is
$D_s^{-1}=\diag(e^{s/2},e^{s/2},e^{-s})$. Thus every vague
subsequential limit is a scalar multiple of Haar probability.
Tightness makes the scalar one, proving the theorem.
\end{proof}

\paragraph{Relation to the published question.}
Shi's Theorem~1.4 uses an entropy fraction exceeding $2/3$ for
its Dirichlet consequence. Remark~1.5 of the cited version asks
whether any nonzero limiting mass is assured below that threshold.
The argument above supplies full mass at every positive entropy.
Only the final identification uses Shi's classification of possible
limits. The compactness and comparison proofs preceding it are
independent of that classification.

\section{An almost-sure consequence}
\begin{corollary}
Under Theorem~\ref{torus}, for $\lambda$-almost every $v$ a
subsequence of empirical probabilities for $D_s U_v\Z^3$ converges
to $m_X$. In particular the forward orbit visits every open set
at arbitrarily large times. Dirichlet's theorem admits no fixed
factor improvement for these $v$, for either a linear form or
simultaneous approximation in the maximum norm.
\end{corollary}
\begin{proof}
On the one-point compactification, take distributions of the random
empirical probabilities. Any limit is supported on invariant
probabilities by the interval endpoint bound applied to a countable
dense family of continuous functions and rational times. Its
barycenter is $m_X$ by Theorem~\ref{torus}. This is an extreme
invariant probability by ergodicity of the unbounded diagonal flow
(Howe--Moore~\cite{HM}). Thus the limit distribution is a point mass.
Convergence in probability gives almost sure convergence along a
deterministic subsequence, which implies the visit assertion.

Near $\Z^3$ both the primal and dual first minima exceed any
prescribed $\theta<1$. A linear-form improvement $|q|\le H$,
$|v q-p|\le c H^{-2}$ for every large $H$, $0<c<1$, gives a
primal vector of norm at most $c^{1/3}$ at every large time by
taking $H=c^{1/3}e^{s/2}$. The simultaneous improvement
$|q|\le H$, $|qv-p|\le c H^{-1/2}$ similarly gives a dual vector
of norm at most $c^{2/3}$ by taking $H=c^{2/3}e^s$.
In both cases denominators are nonzero. This contradicts the visits.
\end{proof}
\noindent For a boundary example take the point mass at zero on the
torus. Its entropy is zero and $D_s\Z^3$ diverges with two short
vectors. Even for positive entropy the corollary asserts only a
subsequence for almost every individual orbit.

\section{Discrete sampling and restrictions}
There is a useful strengthening of the conclusion for measures.
For every fixed $b>0$, $t_0\in\R$ and every probability $\sigma'$
absolutely continuous with respect to the initial measure $\sigma$
of Theorem~\ref{torus},
\begin{equation}
 \frac1N\sum_{k=0}^{N-1}(D_{kb+t_0})_*\sigma'\longrightarrow m_X .
\end{equation}
In particular the initial toral measure may be restricted to an
arbitrary positive-measure subset and normalized.

First use $\sigma$ and $t_0=0$. On the one-point compactification
any subsequential limit $\omega$ of these discrete averages is
$D_b$-invariant. Its translates over $[0,b]$ have barycenter $m_X$
by Theorem~\ref{torus}, since the corresponding finite averages
fill exactly $[0,Nb]$. Haar probability is ergodic for $D_b$ by
Howe--Moore, hence extreme among invariant probabilities. Thus
almost every translate of $\omega$ is Haar, and $\omega=m_X$.

If $\sigma'\le C\sigma$, every limit from $\sigma'$ is invariant
and dominated by $C m_X$, hence Haar by ergodicity. Approximation
in total variation by normalized bounded densities gives the
general assertion. A fixed initial time shift simply translates
the limit. Neither the discrete conclusion nor the continuous
one requires a common rate of convergence in $\lambda$ or $b$.

\paragraph{Limit of the argument.}
Activity of the fiber coordinate in Theorem~\ref{dual} is substantive.
For a compact invariant family of planar lattices embedded as
$\Lambda\oplus\Z e_3$, the flow $D_s$ contracts the whole plane.
Then $\lambda_2\to0$ uniformly by compactness, consistent with
Theorem~\ref{main}. On a single periodic projected orbit the
positive entropy must instead come from the fiber.

\section{Tightness for individual orbits}
The preceding convergence of averaged measures leaves open the
possibility that a typical orbit loses mass on exceptional sequences
of time horizons. We can rule out this loss separately.

\begin{theorem}\label{pointwise}
Under the hypotheses of Theorem~\ref{torus}, for $\lambda$-almost
every $v$ the family
\[
             \frac1R\int_0^R\delta_{D_s U_v\Z^3}\,ds,\qquad R\ge1,
\]
is tight. This also holds for empirical measures sampled at any
fixed positive step. All vague accumulation points have mass one.
\end{theorem}

\paragraph{Strategy.}
Work first with a typical point of the suspension law $\mu$. For
both $T$ and its reversal, the periodic projection in Section~6
forces the $y$ coordinate to be active and the horizontal shear
$x$ to vanish on the chosen past fibers. In the reversed argument
exchange the first two axes (using a signed permutation preserving
$e_3$). The flow $D_s$ is unchanged. Choose the same sufficiently
small ergodic step $\tau$ for both orientations. Use the grid
\[
                 s=k\Delta,\qquad \Delta=2\tau/3.
\]
We need two changes to the earlier proof. The primal and dual
comparisons must now run on the very same trajectory. Also, the
thin-event estimate must bound upper time densities along that
trajectory.

\paragraph{Primal comparison on this grid.}
At $D_s L_0=B_s L$ put $L=T_{-s/2} L_0$. For a short primitive
vector $(X,Y,Z)$, choose the orientation with $|X|\ge|Y|$.
The bound $j=\log(\eta/|X|)\le s$ applies as before. Use
\[
 n=\lfloor j\rfloor,\quad a=n/2,\quad h_n=\eta e^{-(1-d)a},
 \quad b_n=\lfloor(n+da)/\tau\rfloor,\quad r=2s-\tau b_n .
\]
In this section $0<d<1/4$ is fixed. The same candidate at
$D_{s-a}L_0=B_{s-a}T_{a/2}L$ has norm at most $\eta e^{-a}$,
since it equals $(e^{a/2}X,e^{a/2}Y,e^{-a}Z)$.

Let $H_{s,n}$ now denote the event on $L$ with this candidate,
the stated orientation, and earlier primal second minimum
$\ge4h_n$. For $E=T_r H_{s,n}$ the earlier comparison matrix is
$Q=B_{s-a}T_{a/2-r}$. Only the shear $y$ occurs. Its displacement
coefficient is
\[
    |X| e^{2s-a-r}=\eta e^{-j-a+\tau b_n}
                              \in[e^{-1-\tau}h_n,h_n].
\]
The two earlier primitive vectors therefore agree up to sign after
transport, giving $y$-diameter $O(e^{-da})$ on each past fiber.
For the dual case take exactly $H^*_{s,n}$ and the parameters of
Section~5. Its $y$-diameter after translation is $O(e^{-n/8})$.
In all three tests (two primal orientations and one dual), the
translated event $E_{k,n}$ is now tested at
\[
                    T_r L=F^{k-b_n}L_0 .
\]
This alignment uses $3s/2=k\tau$ and is why we chose this grid.

\section{From conditional probabilities to time densities}
Use the constants $c,C$ for the relevant diameter bound, the
partitions of Section~2 and $N_n=\lfloor cn/(2\tau)\rfloor$.
For each fixed $k,n$ the proof of~\eqref{thin} actually gives
a random variable $0\le W_{k,n}\le1$ which dominates membership
in $E_{k,n}$ when the required number of visits to $G$ occurs.
It is measurable with respect to $\xi_{N_n+m}$, and
\begin{equation}\label{cond}
 \EE(W_{k,n}\mid\xi_0)\le m q^{pN_n/(2m)}=:a_n .
\end{equation}
Indeed use the sum of the $m$ products in that proof, multiplied
by $q^{pN_n/(2m)}$ and capped at one. Successive conditioning
bounds each product even conditionally on $\xi_0$.

For each test the ratio $N_n/b_n$ tends to a strictly positive
number below one. Thus as in~\eqref{err} the set $Z_J$ where
some backward block for $n\ge J$ fails the visit test has mass
tending to zero. Along the orbit this exception is contained in
$\{F^kL_0\in Z_J\}$, with frequency $\mu(Z_J)$ almost surely.

Put $V_{k,n}=W_{k,n}\circ F^{k-b_n}$. Set it to zero for $n>k\Delta$ where the event is empty.
Subtract $\EE(V_{k,n}\mid\xi_{k-b_n})$ to obtain $Y_{k,n}$.
Here $\xi_i=F^{-i}\xi$ for all integer $i$. By~\eqref{cond} the
term subtracted is at most $a_n$. Since $0\le V_{k,n}\le1$,
$\EE Y_{k,n}^2\le a_n$ as well.

At each fixed $n$, terms $Y_{k,n}$ are orthogonal whenever their
$k$ indices differ by more than $N_n+m$, by nestedness of the
filtration and measurability at $k-b_n+N_n+m$. Thus
\[
  \left\|\sum_{k\le K}\sum_{n\ge J}Y_{k,n}\right\|_{L^2}
   \le \sum_{n\ge J}\sqrt{K(2N_n+2m+1)a_n}=O(\sqrt K).
\]
Here $k$ starts at one, and the sum converges by exponential
decay. Chebyshev and Borel--Cantelli on dyadic horizons show that
the centered sum is $o(K)$ almost surely. Monotonicity between dyadic horizons gives
\[
 \limsup_{K\to\infty}\frac1K\sum_{k=1}^K
       1_{\{\text{some test event at } k,\ n\ge J\}}
       \le \mu(Z_J)+2\sum_{n\ge J}a_n
\]
for each of the three tests separately. The left side refers to
membership of $F^{k-b_n}L_0$ in $E_{k,n}$ for some $n\ge J$.
The right side tends to zero. All these conclusions may be imposed
simultaneously for countably many $J$ and a sequence $d\downarrow0$.

\section{Completing the pathwise argument}
On this same grid a primal first minimum below $\eta e^{-J}$
outside the exceptional times forces second minimum $<4h_n$ at
$s-a$. The forward norm of $D_t$ is $e^t$ for $t\ge0$. Hence
on $[s-a,s-2da]$ the second minimum is below
$4\eta e^{-dJ/2}$. Among the last $\lfloor a/\Delta\rfloor+1$
samples ending at $s$, the fraction is at least
$1-2d-O(\Delta/a)>1-3d$ for large $J$.

The discrete version of Section~4 follows by taking partial sums
in place of integrals and comparing to their running minima.
It bounds the upper time density of the deep first-minimum event
with second minimum above any fixed positive cutoff by
$3d/(1-3d)$ plus a term tending to zero with $J$. Letting $d$
decrease gives the joint-tail conclusion along the orbit.

The cross product argument of Section~5 now gives vanishing upper
densities for small dual second minima as the cutoff decreases.
Outside the dual test exceptions, small dual first minimum forces
small dual second minimum on the first eighth of the preceding
interval of length $a$. The grid fraction exceeds $1/9$ for large
$J$. Another application of the discrete maximal inequality gives
vanishing upper densities for small dual first minima. By Mahler
and duality the empirical probabilities are tight on this grid.
Finite initial horizons cause no problem.

Between grid times all lattices belong to translates by the compact
family $D_{[0,\Delta]}$. Thus tightness holds for continuous
averages. Conversely a compact set capturing all but a small
fraction of continuous times, enlarged by $D_{[-b,0]}$, captures
the same fraction of the corresponding left endpoints at any step
$b>0$, by comparing each interval with its endpoint.

Finally for almost every toral parameter $v$, almost every
suspension phase $t$ gives the property for $T_t G_0 U_v\Z^3$
by Fubini. Translate back by the commuting fixed matrix
$(T_tG_0)^{-1}$. This proves Theorem~\ref{pointwise}, using the
same square reduction for negative eigenvalues.\hfill$\square$

\paragraph{What remains.}
The argument rules out loss of mass on individual subsequences.
Identifying every individual limit as Haar is stronger. Shi's
classification as used in Section~6 applies to the averages of
the source law, and no such identification for an arbitrary
individual subsequence is used here.

\section{All shifts in the Littlewood products}
Theorem~\ref{torus} supplies the no-escape hypothesis of
Einsiedler, Fishman and Shapira~\cite[Theorem 1.8]{EFS} for the
two-dimensional hyperbolic toral case. Their upper-column convention
is obtained by inverse transpose followed by conjugation by
$\diag(-1,-1,1)$. The row $-v$ becomes the column $-v^t$
and $D_s$ becomes $\diag(e^{s/2},e^{s/2},e^{-s})$.
These transformations preserve Haar probability and compactness. Acting on columns instead of
rows replaces the toral automorphism by its transpose. The
positive-dimension condition follows from positive entropy in this
setting~\cite[Remark 1.4]{EFS}.

Consequently, by their theorem and Definition 1.3, for
$\lambda$-almost every $v=(v_1,v_2)$ both conclusions below hold
on one full-measure set. Write $\|x\|$ for distance to $\Z$.
For every $(\theta_1,\theta_2)\in\R^2$,
\[
  \liminf_{|q|\to\infty}|q|\,
     \|qv_1-\theta_1\|\,\|qv_2-\theta_2\|=0 .
\]
For every $\theta\in\R$,
\[
 \liminf_{\substack{(j,k)\in\Z^2\\ |jk|\to\infty}}
        |jk|\,\|jv_1+kv_2-\theta\|=0 .
\]
The two-sided denominator and the product condition are part of
these conclusions. The quantifier over shifts comes from the
dense-orbit implication in~\cite{EFS}. It cannot be obtained by
intersecting uncountably many fixed-shift full-measure sets.
This concerns typical slopes for the specified invariant laws.
It allows exceptional individual slopes with special shifts.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\end{document}